\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\QQ}{\mathbb Q}
\title{Polynomial fronts of the iterated partition--conjugate union}
\author{Daniel Cahill\thanks{Research portfolio: \url{https://daniel-cahill.drakokorian.chatgpt.site/}. ORCID: \href{https://orcid.org/0009-0009-0829-9389}{0009-0009-0829-9389}.}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For the partitions obtained from $(1)$ by repeatedly taking the multiset union of a partition and its conjugate, we prove both polynomial-front assertions proposed by Peter J. Taylor in 2014. For every $n\geq3$, the difference between $F_{k-1}$ and the $n$th largest part agrees with a rational polynomial of degree $n-3$ and leading coefficient $1/(n-3)!$ at every $k\geq3n-4$. For every $n\geq2$, the multiplicity of $n$ agrees with a polynomial of degree $n-1$ and leading coefficient $1/(n-1)!$ at every $k\geq3n-1$. The key is a uniform finite-time crossing inequality for the conjugate rows. A finite initial certificate and two comparison recurrences establish that inequality for all indices.
\end{abstract}

\section{The conjecture and the exact recurrence}
Let $\lambda^{(1)}=(1)$ and $\lambda^{(k+1)}$ be the sorted multiset union of $\lambda^{(k)}$ and its conjugate. We use $F_0=0$, $F_1=1$, and $F_{k+2}=F_{k+1}+F_k$. As in Taylor's long 2014 preprint \cite[p.~5]{Taylor}, write $a_k(r)$ for the $r$th largest part, padded by zeros, and $b_k(r)$ for the number of parts at least $r$. Define $m_k(r)=b_k(r)-b_k(r+1)$.

Taylor proposed on page 5 that the normalized rank deficit and the part multiplicity are monic polynomials with the degrees and starting times below. The printed rank clause has $n>1$ although its degree and factorial are $n-3$; the same page's footnote already gives the second-largest part $F_{k-1}$. We use the meaningful intended rank range $n\geq3$, retain all multiplicity indices $n\geq2$, and do not claim that the given starting times are best possible.

\begin{theorem}\label{thm:main}
For every integer $n\geq3$ there exists a monic polynomial $P_n\in\QQ[X]$ of degree $n-3$ such that
\[
  a_k(n)=F_{k-1}-\frac{P_n(k)}{(n-3)!}\qquad(k\geq3n-4).
\]
For every integer $n\geq2$ there exists a monic polynomial $Q_n\in\QQ[X]$ of degree $n-1$ such that
\[
  m_k(n)=\frac{Q_n(k)}{(n-1)!}\qquad(k\geq3n-1).
\]
\end{theorem}

The partition iteration was recorded by Nomoto \cite{Nomoto}. Taylor established its relation to the lapidary numbers and the pointwise conjugate recurrence \cite{Taylor, TaylorShort}. The recent work of Chen \cite[Section 8]{Chen} gives detailed estimates at Fibonacci levels and a super-polynomial lower bound for the number of distinct parts. We use a related binomial-sum deficit estimate, but prove a different uniform crossing inequality at a linear time, from which the two exact polynomial assertions follow.

The list $a_{k+1}$ is the descending merge of lists $a_k,b_k$ (with multiplicities), and
\begin{equation}\label{eq:basic}
 b_{k+1}(r)=b_k(r)+a_k(r)\qquad (r\geq1).
\end{equation}
Both lists are nonincreasing and start with $(1,0,\ldots)$ at time 1. Induction on the merge and \eqref{eq:basic} gives the known endpoints
\begin{equation}\label{eq:end}
 a_k(1)=F_k,\quad a_k(2)=F_{k-1},\quad
 b_k(1)=F_{k+1},\quad b_k(2)=F_k-1.
\end{equation}
Indeed the two largest entries of the merged lists are $b_k(1)$ and $a_k(1)$, including the initial tie; the next $b$ endpoints follow by addition.

\section{Two transport inequalities}
For $k\geq2$ and $r\geq3$ we have
\begin{align}
 a_k(r)&\geq b_{k-1}(r-1),\label{eq:a1}\\
 a_k(r)&\geq\min\{F_{k-2},b_{k-1}(r-2)\}.\label{eq:a2}
\end{align}
For \eqref{eq:a1}, take the first $r-1$ old $b$ entries and the first old $a$ entry; the latter equals $F_{k-1}$ and is at least $b_{k-1}(2)$. For \eqref{eq:a2}, take two old $a$ entries and $r-2$ old $b$ entries. If the bound is zero, the claim is automatic. This argument counts entries with multiplicity and includes ties.
Put
\[
 B_k(r)=b_k(r)-F_{k-1},\qquad N_k(r)=\max(0,-B_k(r)).
\]
Subtracting Fibonacci recurrences from \eqref{eq:basic}, \eqref{eq:a1}, and \eqref{eq:a2}, for $k,r\geq3$ we obtain
\begin{align}
 B_k(r)&\geq B_{k-1}(r)+B_{k-2}(r-1),\label{eq:b1}\\
 B_k(r)&\geq B_{k-1}(r)+\min(0,B_{k-2}(r-2)).\label{eq:b2}
\end{align}
In particular $N_k(r)\leq N_{k-1}(r)+N_{k-2}(r-2)$. Set
\[
 A=\tfrac54,\quad Z=\tfrac{179}{100},\quad R=A^3 Z=\tfrac{895}{256},\quad W=\frac1{A^6 Z^2}.
\]
Since $A^2\geq A+Z^{-2}$, induction on $k$ gives
\begin{equation}\label{eq:negative}
 N_k(r)\leq\frac{A^kZ^r}{A^2Z^2}\qquad(k,r\geq1).
\end{equation}
The base rows are immediate: $N_1(r)=0$, $N_2(r)\leq1$ for $r\geq2$, $N_k(1)=0$, and $N_k(2)=0$ for $k\geq3$, by \eqref{eq:end}. The remaining recurrence terms sum to at most the proposed upper bound by the choice of $A,Z$.
With $K_r=3r-2$, iterating \eqref{eq:b1} from time $K_r-2$ and using \eqref{eq:negative} yields, for $r\geq3$, $s\geq0$,
\begin{equation}\label{eq:transport}
 B_{K_r+s}(r)\geq -WR^r+\sum_{j=0}^{s+1}B_{K_{r-1}+j}(r-1).
\end{equation}
Here the first contributing time on the preceding row is exactly $K_r-3=K_{r-1}$.

\section{An initial certificate and an infinite tail}
Set
\[
 \theta=\tfrac85,\quad\rho=\tfrac72,\quad\eta=\tfrac{11}{3},\quad p=\tfrac{161}{100},\quad C=2^{93},\quad f(s)=(s+1)\theta^s.
\]
These satisfy $R<\rho$, $\eta-\rho=1/6$, $WR^{52}\leq C/6$, and $f(s)\geq1$. We also have
\begin{equation}\label{eq:fsum}
 \sum_{j=0}^{s+1} f(j)\geq \eta f(s)\qquad(s\geq0).
\end{equation}
The cases $s=0,1,2$ follow by substitution. For $s\geq2$, the inequality $f(s+2)\geq\eta(f(s+1)-f(s))$ follows after division by $\theta^s$: the difference is linear in $s$, with slope $\theta^2-\eta(\theta-1)>0$ and at $s=2$ has value $5\theta^2-\eta(4\theta-3)\geq0$. Induction proves \eqref{eq:fsum}.

The exact finite initial certificate consists of the following inequalities:
\begin{align}
 B_{3r-2}(r)&\geq0 && (2\leq r\leq51),\label{eq:diagonal}\\
 B_{151+s}(51)&\geq C f(s) && (0\leq s<159).\label{eq:profilefinite}
\end{align}
These 50 and 159 checks require only the first 51 entries of the two lists. A merge of the truncated lists, truncated again to 51, is the exact top 51 of the full merge; entries removed from either sorted list cannot raise its top 51. Pointwise addition also commutes with truncation. Thus the finite calculation uses the actual partitions, not a surrogate model. For reproducibility, the following pseudocode completely specifies the integer checks (the list index is one-based):
\begin{verbatim}
a = b = [1,0,...,0]   # 51 entries
u = 0; v = 1          # F_(k-1), F_k, at k=1
for k = 1,...,309:
    if k>=4 and (k+2)%3==0 and (k+2)/3<=51:
        r=(k+2)/3;  check b[r]>=u
    if k>=151:
        s=k-151;  check b[51]*5^s >=
                     u*5^s + 2^93*(s+1)*8^s
    a,b = descending_merge(a,b)[:51], pointwise_sum(a,b)
    u,v = v,u+v
\end{verbatim}
All these checks pass. The rational constants in the proof involve only small integer powers and factorials. We give their precise tail comparison next.

Let $D_k(r)=F_k-b_k(r)$ for $r\geq2$. It is nonnegative by \eqref{eq:end} and monotonicity of $b_k$. It equals one when $k=1,2$ or $r=2$. By \eqref{eq:a1} and Fibonacci addition,
\[
 D_k(r)\leq D_{k-1}(r)+D_{k-2}(r-1)\qquad(k,r\geq3).
\]
Consequently
\begin{equation}\label{eq:deficit}
 D_k(r)\leq \sum_{j=0}^{r-2}\binom{k}{j}.
\end{equation}
To see this, replace the binomial coefficients with upper index $k-2$ by those with upper index $k-1$ before using Pascal's identity, starting with the indicated base rows. This estimate follows the general binomial-sum deficit approach in \cite[Lemma 8.4]{Chen}; the novel step is its use with the two transports at the crossing time. For $k\geq310$ and $r=51$, each of the 50 terms in \eqref{eq:deficit} is at most $k^{49}/49!$: use $\binom{k}{j}\leq k^j/j!$ and $k/(j+1)\geq1$ for $0\leq j<49$. Thus $D_k(51)\leq50 k^{49}/49!$.

The following four rational inequalities are exact:
\[
 \frac{100\,310^{49}}{49!}\leq p^{306},\qquad
 \left(\frac{311}{310}\right)^{49}\leq p,
 \qquad 2C f(159)\leq p^{306},\qquad
 \theta\frac{161}{160}\leq p.
\]
The ratios of successive terms of $k^{49}$ and $f(k-151)$ decrease with $k$, so these prove for all $k\geq310$ that
\[
 2D_k(51)\leq p^{k-4},\qquad 2C f(k-151)\leq p^{k-4}.
\]
Also $F_{k-2}\geq p^{k-4}$ by Fibonacci induction from $F_2=1,F_3=2$, using $p^2\leq p+1$. Since $B_k(51)=F_{k-2}-D_k(51)$, it follows that
\[
 B_k(51)\geq \tfrac12 p^{k-4}\geq C f(k-151)\qquad(k\geq310).
\]
Together with \eqref{eq:profilefinite}, this proves the required strong initial row for \emph{all} $s\geq0$.

\section{The uniform crossing}
\begin{lemma}\label{lem:cross}
For every $r\geq2$ and $k\geq3r-2$, we have $b_k(r)\geq F_{k-1}$.
\end{lemma}
\begin{proof}
For $2\leq r\leq51$, the diagonal inequalities \eqref{eq:diagonal} initiate the induction. For $r=2$ the endpoint formula gives $B_k(2)=F_{k-2}-1\geq0$ for $k\geq4$. For each next row, \eqref{eq:b1} propagates the diagonal inequality forward because $k-2\geq K_{r-1}$ whenever $k>K_r$.

For $r\geq51$, we prove the stronger inequality
\[
 B_{K_r+s}(r)\geq C\rho^{r-51}f(s)\qquad(s\geq0).
\]
The whole base row was established above. For $r\geq52$, by \eqref{eq:transport}, induction and \eqref{eq:fsum},
\begin{align*}
 B_{K_r+s}(r)&\geq-WR^r+C\rho^{r-52}\sum_{j=0}^{s+1}f(j)\\
 &\geq-WR^r+C\rho^{r-52}\eta f(s)\\
 &\geq C\rho^{r-51}f(s).
\end{align*}
For the last inequality, $WR^r\leq WR^{52}\rho^{r-52}\leq C(\eta-\rho)\rho^{r-52}$ and $f(s)\geq1$. This completes the induction, proving the lemma for every index.
\end{proof}

\section{Exact polynomial fronts}
If $n\geq3$ and $k\geq3n-4$, apply Lemma~\ref{lem:cross} at $r=n-1$, time $k-1$. The old $b$ entry $b_{k-1}(n-1)$ is at least $F_{k-2}=a_{k-1}(2)$. The largest old $b$ entry $F_k$ exceeds the largest old $a$ entry $F_{k-1}$, which exceeds the second old $b$ entry $F_{k-1}-1$. The first $n-1$ old $b$ entries and the first old $a$ entry are at least $b_{k-1}(n-1)$, and at most $n-1$ entries of the merge are strictly greater. This proves the exact identity, including ties,
\begin{equation}\label{eq:sep}
 a_k(n)=b_{k-1}(n-1)\qquad(n\geq3,\ k\geq3n-4).
\end{equation}
By \eqref{eq:basic}, the multiplicity increment equals $a_k(n)-a_k(n+1)$. For $n=2$ and $k\geq5$, this increment is one by \eqref{eq:end} and \eqref{eq:sep}; the actual seed $m_5(2)=2$ gives $m_k(2)=k-3$. For $n\geq3$, applying \eqref{eq:sep} twice shows
\begin{equation}\label{eq:mult}
 m_{k+1}(n)-m_k(n)=m_{k-1}(n-1)\qquad(k\geq3n-1).
\end{equation}
Induct on $n$. The right side in \eqref{eq:mult} is a rational polynomial in $k$ of degree $n-2$ and leading coefficient $1/(n-2)!$ by the preceding case; its argument is in that case's valid time range. For a rational polynomial of degree $d$ and leading coefficient $c$, a discrete antiderivative of degree $d+1$ and leading coefficient $c/(d+1)$ can be constructed using the falling factorials $H_j(X)=X(X-1)\cdots(X-j+1)$. Their identity $H_{j+1}(X+1)-H_{j+1}(X)=(j+1)H_j(X)$ allows one to subtract the top term $cH_d$ and induct on the remaining degree. Fix its constant to match $m_{3n-1}(n)$. Equation \eqref{eq:mult} gives equality for every later integer. Scaling by $(n-1)!$ proves the assertion about $Q_n$.

Finally, by \eqref{eq:end} and \eqref{eq:sep},
\[
 a_k(n)=F_{k-1}-1-\sum_{j=2}^{n-2}m_{k-1}(j).
\]
All terms here lie in the polynomial time range. Thus one may take
\[
 P_n(X)=(n-3)!\left(1+\sum_{j=2}^{n-2}\frac{Q_j(X-1)}{(j-1)!}\right).
\]
For $n=3$ this is $P_3=1$; otherwise the unique top-degree term comes from $j=n-2$. Therefore $P_n$ has exactly degree $n-3$ and is monic. This proves Theorem~\ref{thm:main}.

\section*{Reproduction and disclosure}
The finite certificate is specified in Section 3 and a dependency-free exact integer/rational checker is supplied. The accompanying Lean 4 source implements the literal positive sorted partition lists and their Ferrers conjugates. Its endpoint \texttt{Taylor.full\_original} states both clauses of Theorem~\ref{thm:main}, including existence of the indexed part and the actual equality-count multiplicity. The finite computation is proved equivalent to the full sorted-list merge and conjugate addition; a structurally recursive truncated merge and 39 kernel-checked transitions and guards certify the entire finite initial interval. The subsequent inductions, rational tail bounds and polynomial construction are formalized without additional assumptions. The source-only verification uses Lean 4.19.0, pinned Mathlib dependencies and trust level zero. The final theorem depends only on the usual Lean axioms of propositional extensionality, classical choice and quotient soundness. The author directed the research; OpenAI AI systems assisted with literature screening, discovery, the mathematical proof, formalization, and manuscript preparation. This is a new proof of Taylor's two intended polynomial assertions, not a claim to have originated Nomoto's iteration, Taylor's endpoint recurrences, or Chen's preceding deficit estimates.

\end{document}